\documentclass[a4paper,12pt]{article}

\usepackage[top=2.2cm,bottom=2.2cm,left=2.2cm,right=2.2cm]{geometry}
\usepackage{amsmath,amsthm,amsfonts}
\usepackage[english]{babel}
\usepackage{txfonts}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Odd induced subgraphs and prescribed degree parities},
  pdfauthor={Qinghou Zeng},
  pdfsubject={Odd induced subgraphs and prescribed degree parities},
  pdfkeywords={odd induced subgraph, degree parity, extremal graph theory}
}

\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nequivalence}{2262}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
\fi

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\one}{\mathbf{1}}
\newcommand{\fo}{f_{\mathrm{o}}}
\newcommand{\foe}{f_{\mathrm{oe}}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\Id}{\mathrm{Id}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Diag}{Diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spn}{span}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\renewcommand{\proofname}{\normalfont\bfseries Proof}

\title{Odd induced subgraphs and prescribed degree parities}
\author{Qinghou Zeng\footnote{Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian 350003, China. Research supported by National Key R\&D Program of China (Grant No.~2023YFA1010202) and National Natural Science Foundation of China (Grant No.~12371342). Email: zengqh@fzu.edu.cn.}}
\date{}
\maketitle
\begin{abstract}
We prove that every $n$-vertex graph without isolated vertices contains
an induced subgraph on at least $2n/7$ vertices in which all degrees
are odd, thereby confirming the conjectured optimal constant.
More generally, if each vertex is assigned a degree parity,
we can select at least $2n/7$ vertices so that each has its prescribed
degree parity in the induced subgraph. The largest such set has size
$2n/7$ if and only if all prescribed parities are odd and every component
is the complement of a seven-cycle. For each $n\ge 2$, the sharp lower
bounds are $2\lceil n/7\rceil$ in the all-odd case and $\lceil 2n/7\rceil$
for arbitrary prescriptions. We also show that if the vertices of a graph
are partitioned into $r\ge 1$ pairs, some induced subgraph with all
degrees even meets more than $r/2$ of the pairs.
\end{abstract}

\setlength{\abovedisplayskip}{7.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{\abovedisplayskip}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}



\section{Introduction}

All graphs are finite and simple. Write $\overline G$ for the complement
of a graph $G$, $G[X]$ for the subgraph induced by $X\subseteq V(G)$,
and $N_G(v)$ and $d_G(v)$ for the neighborhood and degree of a vertex $v$.
Let $K_r$ and $C_r$ denote the complete graph and the cycle on $r$ vertices,
respectively. A set $X$ is \emph{even} if all degrees in $G[X]$ are even
and \emph{odd} if they are all odd. A theorem of Gallai, recorded by
Lov\'asz~\cite[Problem~5.17]{Lov}, states that the vertices of any
graph can be partitioned into two even sets, allowing empty parts.
Thus every $n$-vertex graph has an even set of size at least
$\lceil n/2\rceil$, and paths show that this is sharp.
How large an odd set must a graph contain?

Let $\fo(G)$ be the maximum size of an odd set in $G$. Since no odd set
can contain an isolated vertex, we consider graphs without isolated
vertices. Caro~\cite{Caro} and Scott~\cite{Scott} proved lower bounds
of order $\sqrt n$ and $n/\log n$, respectively. Ferber and
Krivelevich~\cite{FK} settled the conjecture that a linear bound holds
by proving $\fo(G)\ge n/10000$. Yang and Zeng~\cite{YZ} improved the
bound to $n/1088$, and Gutin, Hao and Zhou~\cite{GHZ} raised it to $2n/21$.
Zeng~\cite{Zeng} proved $\fo(G)\ge n/5$ using cuts. The key observation
is that if $G[X]$ has a cut across which every vertex has an odd number
of neighbors, then $X$ can be partitioned into two odd sets.

Caro's example~\cite{Caro}, also discussed by Scott~\cite{Scott2},
shows that the best universal constant for $\fo$ is at most $2/7$.
Let $X$ be an odd set in $\overline{C_7}$. Since $|X|$ is even by the
handshaking lemma, $C_7[X]$ is a forest. Its degrees are even because
complementary degrees sum to $|X|-1$. Hence $X$ is independent in
$C_7$, so $|X|\le 3$ and in fact $|X|\le 2$ by parity. Any edge of
$\overline{C_7}$ attains this bound, so $\fo(\overline{C_7})=2$.

Sharp lower bounds for $\fo$ were known for several classes of graphs.
Radcliffe and Scott~\cite{RS} proved the bound $2\lfloor(n+1)/3\rfloor$
for trees on $n\ge 2$ vertices. For graphs without isolated vertices,
Berman, Wang and Wargo~\cite{BWW} obtained $2n/5$ when the maximum
degree is at most three, and Ai et al.~\cite{Four} obtained $2n/7$
when it is at most four.

Ai, Guo, Gutin, Hao and Yeo~\cite{Ai} introduced the following
generalization. Let $\F$ be the field of two elements. A prescription
$p\colon V(G)\to\F$ assigns a degree parity $p_v=p(v)$ to each vertex
$v$. A set $X\subseteq V(G)$ is \emph{$p$-admissible} if
\[
 d_{G[X]}(v)\equiv p_v\pmod 2 \qquad (v\in X).
\]
There is no condition on vertices outside $X$. We put
\[
 f_p(G)=\max\{|X|:X\subseteq V(G),\ X\text{ is }p\text{-admissible}\},
 \qquad \foe(G)=\min_{p\colon V(G)\to\F}f_p(G).
\]
Our $p$ and $f_p$ correspond to $\ell$ and $h_\ell$ in the notation
of Ai et al.~\cite{Ai}. For the all-ones vector $\one$, we have
$\fo(G)=f_{\one}(G)$. The inequality $\foe(G)\le\fo(G)$ can be strict.
For example, opposite parities on $K_2$ give $\foe(K_2)=1<2=\fo(K_2)$.

Ai et al.~\cite{Ai} proved that $\foe(G)\ge n/10004$ for graphs
without isolated vertices. Using a weighted counting identity and an
entropy estimate, Gutin, Hao and Zhou~\cite{GHZ} improved this to
$2n/21$. Guo, Gutin, Hao, Shi, Zhang and Zhou~\cite{Guo} extended the
odd-cut argument of Zeng~\cite{Zeng} to arbitrary prescriptions and
obtained $\foe(G)\ge n/5$.

The best universal constants for $\fo$ and $\foe$ are
\[
 c_{\mathrm{o}}=\inf_G\frac{\fo(G)}{|V(G)|}
 \qquad\text{and}\qquad
 c_{\mathrm{oe}}=\inf_G\frac{\foe(G)}{|V(G)|},
\]
where both infima range over all nonempty graphs without isolated
vertices. Equivalently, for $\sigma\in\{\mathrm{o},\mathrm{oe}\}$,
$c_\sigma$ is the largest $c$ such that $f_\sigma(G)\ge c|V(G)|$ for
every such graph $G$. Guo et al.~\cite[Section~6]{Guo} asked whether
these constants coincide and whether both equal $2/7$. We prove that
$c_{\mathrm{o}}=c_{\mathrm{oe}}=2/7$ and characterize all pairs $(G,p)$
for which $f_p(G)=2n/7$.

\begin{theorem}\label{thm:main}
Let $G$ be an $n$-vertex graph without isolated vertices.
For every $p\colon V(G)\to\F$,
\[
 f_p(G)\ge \frac{2n}{7}.
\]
Equality holds if and only if $p=\one$ and every component of $G$
is isomorphic to $\overline{C_7}$.
\end{theorem}

Both $f_p$ and $\foe$ are additive over components, with $p$ restricted
to each component. Thus $\fo(\overline{C_7})=2$ proves sufficiency in
the equality statement. The characterization concerns equality before
rounding. For $G$ as in the theorem with $7\mid n$, we have
$\fo(G)\ge 2n/7+2$ by parity if $G$ is connected and $n>7$, and
$f_p(G)\ge 2n/7+1$ if some vertex is prescribed even degree.

\begin{corollary}\label{cor:exact}
For $n\ge 2$, let $G$ range over the $n$-vertex graphs without isolated vertices. Then
\[
 \min_G\fo(G)=2\left\lceil\frac{n}{7}\right\rceil
 \qquad\text{and}\qquad
 \min_G\foe(G)=\left\lceil\frac{2n}{7}\right\rceil.
\]
\end{corollary}
\begin{proof}
The lower bounds follow from Theorem~\ref{thm:main} and the fact that
every odd set has even size. For $4\le r\le 7$, let $H_r$ be the subgraph
of $\overline{C_7}$ induced by $r$ consecutive vertices of $C_7$.
Its minimum degree is at least $r-3$, and every odd set in $H_r$ is
also odd in $\overline{C_7}$. Hence
\[
 2\le\lceil 2r/7\rceil\le\foe(H_r)\le\fo(H_r)\le 2.
\]
For $r=2,3$, take $H_r=K_r$. Then $\fo(H_r)=2$.
If we prescribe odd degree at just one vertex, the handshaking lemma
precludes selecting that vertex. Of the remaining vertices, we may
select any one but no two. Thus $\foe(H_r)=1$, as also noted for $K_3$ by
Ai et al.~\cite[proof of Theorem~3.3]{Ai}.

Write $n=7q+r$ with $0\le r\le 6$. If $r\ne 1$, take $q$ copies of $H_7$ and,
if $r\ge 2$, one copy of $H_r$. When $r=1$, instead take $q-1$
copies of $H_7$ together with $H_6$ and $H_2$. These last two
components contribute $4$ to $\fo$ and $3$ to $\foe$.
Additivity gives both equalities.
\end{proof}

A pair consists of two distinct vertices, which need not be adjacent.
A set \emph{meets} a pair if it contains at least one vertex of the pair.
By Gallai's theorem, some even set meets at least half the pairs in
any given collection. To characterize equality in Theorem~\ref{thm:main},
we need a strict inequality when the pairs partition the vertex set.

\begin{theorem}\label{thm:pairs}
Let $F$ be a graph and let $P_1,\ldots,P_r$ be a partition of $V(F)$
into $r\ge 1$ pairs of vertices. Then $F$ has an even set $X$ such that
\[
 \bigl|\{i:X\cap P_i\ne\varnothing\}\bigr|>r/2.
\]
\end{theorem}

\section{Comparing two prescriptions}\label{sec:comparison}

All vector and matrix operations are over $\F$, and we regard each
prescription as a vector indexed by the vertices. For a vector $x$,
we write $\supp x=\{i:x_i\ne 0\}$ for its support and
$|x|=\lvert\supp x\rvert$ for its Hamming weight. For a set $X$ of coordinates,
$x_X=(x_i)_{i\in X}$ denotes the restriction of $x$ to $X$. We reserve
$\one_X$ for the indicator vector of $X$ in the ambient space and write
$e_i$ for the $i$th unit vector. For a matrix $M$, let $M[X,Y]$ denote
the submatrix with row set $X$ and column set $Y$. We write $M[i,Y]$
for $M[\{i\},Y]$.

Fix a graph $G$ and a prescription $p$ on $V(G)$. Write $A=A_G$ for
the adjacency matrix of $G$ and $d=A\one$ for its vector of degree
parities. Let $L\subseteq V(G)$ and put $B=V(G)\setminus L$.
Since $A\one_L=d+A\one_B$, we have
\begin{equation}\label{eq:out}
 L\text{ is }(p+d)\text{-admissible}
 \quad\Longleftrightarrow\quad
 (A\one_B)_i=p_i\quad(i\notin B).
\end{equation}
We say that $B$ satisfies the \emph{external condition} for $p$ if
the right-hand side of~\eqref{eq:out} holds. Two distinct vertices are
\emph{twins} if they have the same neighbors outside the pair.
The following inequality is the main step in proving the lower bound.

\begin{proposition}\label{prop:coupled}
Let $G$ be an $n$-vertex graph without isolated vertices and let
$p\colon V(G)\to\F$. If $p$ is constant on every pair of twins, then
\[
 8f_p(G)\ge 2n+f_{p+d}(G).
\]
\end{proposition}

\begin{proof}[\normalfont\bfseries Proof of the lower bound in Theorem~\ref{thm:main}]
Assuming Proposition~\ref{prop:coupled}, we induct on $n$, with the
empty graph as the base case.
First suppose that $p$ is constant on twin pairs. Twins have equal
degrees, so $p+d$ is also constant on twin pairs. Put
$m=\min\{f_p(G),f_{p+d}(G)\}$ and choose $q\in\{p,p+d\}$ with
$f_q(G)=m$. Applying Proposition~\ref{prop:coupled} to $q$ gives
\[
 8m\ge 2n+f_{q+d}(G)\ge 2n+m,
\]
so $f_p(G)\ge m\ge 2n/7$.

Now suppose that $u,v$ are twins with $p_u\ne p_v$. Let $R$ be the set of
isolated vertices of $G-\{u,v\}$. Every vertex in $R$ has neighborhood
exactly $\{u,v\}$ in $G$. Put $R_j=\{i\in R:p_i=j\}$ for $j=0,1$,
$r=|R|$ and $F=G-(R\cup\{u,v\})$. The graph $F$ has no isolated
vertices.

Apply induction to $F$ with prescription $p_{V(F)}$ and add $R_0$ to
the resulting set. Alternatively, apply induction to $F$ with
$p'_i=p_i+A_{iu}$ for $i\in V(F)$ and add $R_1$ to obtain a set $Y$.
Since $u$ and $v$ have the same neighbors in $Y$ and $p_u\ne p_v$,
exactly one of them, say $w$, satisfies $|N_G(w)\cap Y|\equiv p_w\pmod 2$.
Adding $w$ restores the prescribed parities on $Y\cap V(F)$ and gives
each vertex of $R_1$ one neighbor. Consequently
\[
 f_p(G)\ge \frac{2(n-r-2)}7+\max\{|R_0|,1+|R_1|\}>\frac{2n}7.
\]
Indeed, three times the maximum is at least $|R_0|+2(1+|R_1|)\ge r+2$,
and $(r+2)/3>2(r+2)/7$. Thus equality requires $p$ to be constant on
twin pairs.
\end{proof}

To prove Proposition~\ref{prop:coupled}, we start with a largest
$(p+d)$-admissible set and delete $t$ vertices from its complement.
The key point is to obtain, for the \emph{same} set of deleted vertices,
\[
 3f_p(G)\ge n-t,\qquad 2f_p(G)\ge f_{p+d}(G)+2t.
\]
Adding twice the first inequality to the second eliminates $t$.
Section~\ref{sec:linear} establishes the two bounds under suitable
hypotheses, and Section~\ref{sec:deletion} shows how to choose the
vertices to delete. In the equality case, Section~\ref{sec:triples}
yields a partition into triples. In Section~\ref{sec:graph} we prove
Theorem~\ref{thm:pairs} and recover the components of $G$.

\section{Families of admissible sets}\label{sec:linear}

Write $\Diag(b)$ for the diagonal matrix with diagonal vector $b$,
and $\diag M$ for the diagonal of a square matrix $M$, viewed as a vector.
We write $M^T$, $\ker M$ and $\im M$ for the transpose, kernel and image
of $M$. Orthogonality refers to the standard dot product unless stated otherwise.
We use the fact, recorded by Minevich~\cite{Minevich}, that every
symmetric matrix $M$ over $\F$ satisfies
\begin{equation}\label{eq:diag}
 \diag M\in\im M.
\end{equation}
Indeed, $h^T\diag M=h^TMh=0$ for $h\in\ker M$, and
$\im M=(\ker M)^\perp$. If $M$ agrees with the adjacency matrix of a
graph off the diagonal, the support of any solution of $Mx=\diag M$
is an even set, since the diagonal term cancels at each selected vertex.
In particular, $M=A+\Diag(A\one)$ satisfies $M\one=0$, so a solution $x$
and its complement $x+\one$ give Gallai's partition into two even sets.

\subsection{A subspace on which many linear forms remain nonzero}

Write $\odot$ for coordinatewise multiplication and $K\le P$ to
indicate that $K$ is a subspace of $P$. A linear form is \emph{active}
on a subspace if its restriction to that subspace is nonzero.

\begin{lemma}\label{lem:pair}
Let $m\ge 0$ be an integer and let $P$ be an $m$-dimensional subspace of
$\F^m\times\F^m$ such that $q^Tz=0$ for all $(q,z)\in P$.
For any finite multiset of nonzero linear forms on $P$, there is a
subspace $K\le P$ such that $q\odot z=0$ for every $(q,z)\in K$ and
at least half of the listed forms are active on $K$, counting multiplicity.
\end{lemma}
\begin{proof}
In this proof, orthogonal complements are taken with respect to the
nondegenerate pairing
\[
 \langle(q,z),(q',z')\rangle=q^Tz'+z^Tq'.
\]
Polarizing $q^Tz=0$ gives $P\subseteq P^\perp$, so $P=P^\perp$ by
dimension. Regard $q_i,z_i$ as coordinate forms on $P$. For
$J\subseteq\{1,\ldots,m\}$ choose $\ell_j\in\{q_j,z_j\}$ for each
$j\in J$ and let $L=\{w\in P:\ell_j(w)=0\text{ for all }j\in J\}$.

For each $i\notin J$, the restrictions of $q_i$ and $z_i$ to $L$ are
distinct. Otherwise $q_i+z_i$ would vanish on the common kernel of
the $\ell_j$ and hence lie in their span on $P$. Under the pairing,
the resulting relation gives a vector of $P^\perp=P$ with $(1,1)$
at $i$ and at most one nonzero entry in every other pair, contradicting
$q^Tz=0$.

We prove by induction on $m-|J|$ that for any list of nonzero forms
on $L$ there is a subspace $K\le L$ with the required properties.
If all products $q_i z_i$ vanish on $L$, take $K=L$. Otherwise there
is some $i\notin J$ with $q_i=z_i=1$ at a point of $L$. Interchange
$q_i$ and $z_i$ if necessary so that the multiplicity $a$ of $q_i$ in
the list is at most that of $z_i$.
Set aside $a$ copies of each. All remaining forms stay nonzero on
$L\cap\ker q_i$, since over $\F$ the only nonzero form on $L$
vanishing there is $q_i$. This hyperplane corresponds to adjoining $i$
to $J$ with $\ell_i=q_i$. Apply induction there to the remaining list
to obtain $K_0$.

For each $j\notin J\cup\{i\}$ choose one of $q_j,z_j$ that vanishes
on $K_0$. This is possible since the projection of $K_0$ onto the
$j$th pair is a subspace avoiding $(1,1)$. Let $K$ be the subspace
of $L$ cut out by these new equations alone. In particular, $K_0\le K$,
and we do not impose $q_i=0$ in defining $K$. All products other than
$q_i z_i$ vanish on $K$, so $q^Tz=0$ forces $q_i z_i$ to vanish too.
Our earlier observation, applied with $J$ enlarged to
$\{1,\ldots,m\}\setminus\{i\}$, shows that $q_i,z_i$ are distinct on $K$.
They cannot both be nonzero, since they would then be independent
over $\F$ and attain $(1,1)$. Thus exactly $a$ of the $2a$ reserved
copies are active on $K$, and every form active on $K_0$ remains active
on $K$. This completes the induction. Taking $J=\varnothing$ proves the lemma.
\end{proof}

\subsection{Symmetric differences and translations}

For the rest of this section, fix a graph $F$ on $U$ and a prescription
$p\colon U\to\F$. We allow isolated vertices. Write $A=A_F$ and let
$\F^U$ denote the space of binary vectors indexed by $U$. Suppose
$S\subseteq U$ satisfies the external condition~\eqref{eq:out} for $p$
in $F$, and put $N=U\setminus S$. For $b\in\F^U$, fix
\[
 b_i=p_i+(A\one_S)_i\qquad(i\in S)
\]
and allow $b_N$ to vary freely. We call each matrix $M=A+\Diag(b)$
a \emph{completion} for $S$. The matrix $C=M[U,S]$ is independent of
$b_N$, and $C\one=M\one_S=p$. For the remainder of this section,
assume that the columns of $C$ are linearly independent. Put
\[
 H=\ker C^T,\qquad
 W=\{i\in U:h_i=0\text{ for every }h\in H\}.
\]
Thus $\dim H=|N|$ and $p^Th=0$ for every $h\in H$.

Consider the family
\[
 \cF=\{x\in\F^U:\supp x\text{ is }p\text{-admissible and }
                         C^Tx=p_S+b_S\}.
\]
This family is the union, over all completions $M=A+\Diag(b)$,
of the solution sets of
\begin{equation}\label{eq:system}
 Mx=p+b.
\end{equation}
For each completion a solution exists by~\eqref{eq:diag}, since
$p=M\one_S$ and $b=\diag M$. Every solution belongs to $\cF$, as
the diagonal cancels at selected vertices and the rows indexed by $S$
give $C^Tx=p_S+b_S$. Conversely, for $x\in\cF$ and $i\in N$, choose
$b_i=p_i+(Ax)_i$ if $x_i=0$ and either value if $x_i=1$. The resulting
completion satisfies~\eqref{eq:system}.

\begin{lemma}\label{lem:change}
Every $h\in H$ can be written as $x+y$ with $x,y\in\cF$ such that
\begin{equation}\label{eq:supported}
 \supp x\cup\supp y\subseteq S\cup\supp h.
\end{equation}
Moreover, given $x\in\cF$ and a finite multiset of indices in
$U\setminus W$, there is a subspace $D\le H$ such that
$x+D\subseteq\cF$ and at least half of the corresponding coordinate
forms $h\mapsto h_i$ are active on $D$, counting multiplicity.
\end{lemma}
\begin{proof}
Given $h\in H$, put $Y=S\cup\supp h$. Choose a completion $M$ with
$b_i=(Ah)_i$ for $i\in Y\setminus S$ and set $B=M[Y,Y]$. Then $Bh_Y=0$,
since $(Mh)_S=C^Th=0$ and $h_i=1$ on $Y\setminus S$. Also
$B\one_S=p_Y$, where $\one_S$ is indexed by $Y$. By~\eqref{eq:diag},
$Bu=p_Y+\diag B$ has a solution $u$, and $u+h_Y$ also solves this system.
Extend both vectors by zero outside $Y$. The equations on $S$ still
hold, and all selected vertices lie in $Y$, so the extensions belong
to $\cF$. Their sum is $h$.

Next fix $x\in\cF$ and choose a completion satisfying~\eqref{eq:system}.
For $h\in H$, put
\[
 z=(Mh)_N,\qquad q=h_N+x_N\odot z.
\]
Since $(Mh)_S=0$, $z_i^2=z_i$ and $p^Th=0$, we have
\[
 q^Tz=h^TMh+x^TMh=b^Th+(p+b)^Th=0.
\]
The map $\phi\colon H\to\F^N\times\F^N$ given by $\phi(h)=(q,z)$ is
linear and injective. Indeed, $q=z=0$ implies $h_N=0$ and $Mh=0$,
whence $Ch_S=0$ and $h=0$. Thus $\dim\phi(H)=|N|$.

For $x+h$ the equations on $S$ are unchanged. For $i\in N$ the
residual in~\eqref{eq:system} is $z_i$. By the definition of $\cF$,
this residual need only vanish where $(x+h)_i=1$. Since $z_i^2=z_i$,
\[
 x+h\in\cF\quad\Longleftrightarrow\quad
 (x_N+h_N)\odot z=0\quad\Longleftrightarrow\quad q\odot z=0.
\]
Each listed index $i$ gives a nonzero form $\phi(h)\mapsto h_i$
on $\phi(H)$, since $i\notin W$. Let $K$ be the subspace given by
Lemma~\ref{lem:pair} for these forms on $\phi(H)$. Then
$D=\phi^{-1}(K)$ has the required number of active coordinate forms,
and the equivalence above gives $x+D\subseteq\cF$.
\end{proof}

The next lemma gives translations supported on $S$.

\begin{lemma}\label{lem:shift}
If $Z\subseteq N$ and $\one_Z\in\im C$, there is a unique vector $v$
supported on $S$ such that $Mv=\one_Z$ for every completion $M$.
Moreover, $v\in H$, every $x\in\cF$ has even weight on $Z$, and
$x+v\in\cF$ whenever $x\in\cF$ vanishes on $Z$.
\end{lemma}
\begin{proof}
Since $\one_Z\in\im C$ and the columns of $C$ are independent, the
system $Cv_S=\one_Z$ has a unique solution. Extend it by zero on $N$.
Then $Mv=\one_Z$ for every completion, so $C^Tv=(Mv)_S=0$. Also
\[
 b^Tv=v^TMv=0,\qquad p^Tv=\one_S^TMv=0.
\]
For $x\in\cF$ choose a completion satisfying~\eqref{eq:system}. Then
$\one_Z^Tx=v^TMx=v^T(p+b)=0$. If $x_Z=0$, replacing $x$ by $x+v$
changes the left-hand side of~\eqref{eq:system} only on $Z$, where
$x+v$ still vanishes. Since $Z\subseteq N$, we have $x+v\in\cF$.
\end{proof}

\subsection{Two lower bounds}

For $D\le H$, let $\supp D=\bigcup_{h\in D}\supp h$ be the set of
coordinates active on $D$. Each such coordinate takes the value one on
exactly half the vectors in $D$. Thus for $x\in\F^U$ and $Q\subseteq U$,
\begin{equation}\label{eq:average}
 \frac1{|D|}\sum_{h\in D}|(x+h)_Q|
 =\frac{|\supp D\cap Q|}{2}+|\supp x\cap(Q\setminus\supp D)|.
\end{equation}

\begin{lemma}\label{lem:third}
Under the assumptions above, $2f_p(F)\ge |N|$. If $W\subseteq N$,
then also $3f_p(F)\ge |U|$.
\end{lemma}
\begin{proof}
The coordinate forms span the dual of $H$. Choose $|N|$ of them
forming a basis. There is an $h\in H$ on which they all take the
value one, so $|h|\ge |N|$. By Lemma~\ref{lem:change}, $h$ is the
sum of two members of $\cF$, proving the first bound.

Suppose now that $W\subseteq N$. For each $w\in W$ we have
$e_w\in H^\perp=\im C$. Apply Lemma~\ref{lem:shift} with $Z=\{w\}$
to obtain $v_w$. Every $x\in\cF$ vanishes on $W$, and adding any
$v_w$ preserves this property and membership in $\cF$. Thus for
$\mathcal V=\spn\{v_w:w\in W\}$ we have $\mathcal V\le H$ and
$x+\mathcal V\subseteq\cF$. Moreover $\dim\mathcal V=|W|$, since
the images $Mv_w=e_w$ are independent.

Put $P=\supp\mathcal V\subseteq S$ and $Q=U\setminus(P\cup W)$. Choose
$x\in\cF$ maximizing $s=|x_Q|$. Apply Lemma~\ref{lem:change} to the
coordinates in $Q$ where $x$ vanishes, and let $D$ be the resulting
subspace. For $j=0,1$ put $a_j=|\{i\in Q\cap\supp D:x_i=j\}|$.
The choice of $D$ gives $a_0\ge (|Q|-s)/2$. By~\eqref{eq:average},
the mean weight on $Q$ over $x+D$ is $s+(a_0-a_1)/2\le s$ by maximality. Hence
\[
 (|Q|-s)/2\le a_0\le a_1\le s,\qquad\text{so}\qquad 3s\ge |Q|.
\]

The vectors in $x+\mathcal V$ agree with $x$ on $Q$ and have mean
weight $|P|/2$ on $P$. Since $\dim\mathcal V=|W|$, the projection
of $x+\mathcal V$ onto some $|W|$ coordinates in $P$ is surjective,
so these coordinates can all be set to one. Taking the better bound gives
\[
 f_p(F)\ge s+\max\bigl\{|P|/2,|W|\bigr\}
 \ge s+\frac23\cdot\frac{|P|}{2}+\frac13|W|
 \ge\frac{|U|}{3}.
 \qedhere
\]
\end{proof}

\section{Choosing the deleted vertices}\label{sec:deletion}

To apply both parts of Lemma~\ref{lem:third}, we will choose $U$ and
$S$ so that, in the notation of Section~\ref{sec:linear}, $C$ has
linearly independent columns and $W\subseteq N$.

\begin{proof}[\normalfont\bfseries Proof of Proposition~\ref{prop:coupled}]
Write $V=V(G)$. Choose a largest $(p+d)$-admissible set $L$ and put
$B=V\setminus L$. By~\eqref{eq:out}, $B$ is a smallest set satisfying
the external condition for $p$. Fix a completion $M$ for $B$ in $G$,
so $M\one_B=p$. By minimality, for $h\in\F^V$ we have
\begin{equation}\label{eq:min}
 h\ne 0,\quad \supp h\subseteq B
 \quad\Longrightarrow\quad
 \supp(Mh)\cap(L\cup\supp h)\ne\varnothing.
\end{equation}
Indeed, if~\eqref{eq:min} failed, $M(\one_B+h)=p+Mh$ would agree
with $p$ on $L\cup\supp h$. On these rows the diagonal contributes
nothing, so $B\setminus\supp h$ would be a smaller set satisfying
the external condition. In particular, the columns of $M[V,B]$ are
linearly independent.

Let $Z=\{i\in B:e_i\in\im M[V,B]\}$. For $i\in Z$ let $u_i$ be the
unique vector supported on $B$ with $Mu_i=e_i$. By~\eqref{eq:min},
$(u_i)_i=1$. For distinct $i,j\in Z$, symmetry gives
$(u_i)_j=u_i^TMu_j=(u_j)_i$. If both entries were one, then
$u_i+u_j$ would vanish at $i,j$ while $M(u_i+u_j)=e_i+e_j$,
contradicting~\eqref{eq:min}. For $i\in Z$ put $R_i=\supp u_i\setminus\{i\}$. Thus
\begin{equation}\label{eq:blocks}
 u_i=e_i+\one_{R_i},\qquad R_i\subseteq B\setminus Z,\qquad
 Mu_i=e_i,\qquad u_i^Tp=u_i^TM\one_B=1.
\end{equation}
Each $R_i$ has size at least two. If $R_i=\varnothing$, then $i$ is
isolated. If $R_i=\{j\}$, then $M(e_i+e_j)=e_i$ makes $i,j$ twins,
but $p_i+p_j=u_i^Tp=1$, contrary to the hypothesis.

Choose an inclusion-maximal set $I\subseteq Z$ such that the sets
$R_i$ for $i\in I$ are pairwise disjoint. Put $t=|I|$, $R=\bigcup_{i\in I}R_i$ and
\[
 U=V\setminus I,\qquad S=B\setminus(I\cup R),\qquad N=L\cup R.
\]
Since $\one_S=\one_B+\sum_{i\in I}u_i$, we have $M\one_S=p+\one_I$.
Restricting to $U$ shows that $S$ satisfies the external condition
for $p_U$ in $G[U]$ and that $M[U,U]$ is a completion for $S$.
In the notation of Section~\ref{sec:linear}, $C=M[U,S]$, $H=\ker C^T$
and $W=\{j\in U:e_j\in\im C\}$, since $H^\perp=\im C$.

For $i\in I$, transposing $Mu_i=e_i$ and restricting to $S$ gives
\[
 M[i,S]=\sum_{r\in R_i} M[r,S].
\]
All rows on the right are retained. Hence $C$ has the same rank
as $M[V,S]$, namely $|S|$. Suppose that $j\in W\cap S$, and choose
$y\in\F^S$ with $Cy=e_j$, where $e_j$ is indexed by $U$.
As $j\notin R_i$ for every $i\in I$, the displayed row identity gives
$M[i,S]y=0$ for all $i\in I$. Thus $M[V,S]y=e_j$, now with $e_j$
indexed by $V$. It follows that $j\in Z\setminus I$ and that the zero
extension of $y$ to $V$ is $u_j$. But $R_j$ meets $R$ by maximality
of $I$, contradicting $\supp u_j\subseteq S$. Hence $W\subseteq N$.

Put $f=f_p(G)$. Every $p_U$-admissible set in $G[U]$ is $p$-admissible
in $G$. Applying both parts of Lemma~\ref{lem:third} with the same
choice of $U$ and $S$ gives
\[
 3f\ge |U|=n-t,\qquad 2f\ge |N|=f_{p+d}(G)+|R|.
\]
Since $|R|=\sum_{i\in I}|R_i|\ge 2t$, all three terms on the right in
\begin{equation}\label{eq:both}
 8f-2n-f_{p+d}(G)
   =2(3f-|U|)+(2f-|N|)+(|R|-2t)
\end{equation}
are nonnegative. This proves the proposition.
\end{proof}

Equality in Proposition~\ref{prop:coupled} alone does not characterize
the extremal graphs in Theorem~\ref{thm:main}. For example, let
$G$ be the complement of the path $1,\ldots,6$ and let $p=\one$.
Since $G$ is an induced subgraph of $\overline{C_7}$ and has an edge,
$f_p(G)=2$. Each vertex outside $\{2,5\}$ has exactly one neighbor
in this pair. The empty set fails the external condition, as does
every singleton since $G$ has no universal vertex. Thus
$f_{p+d}(G)=4$ by~\eqref{eq:out}.
Here $8f_p(G)=2n+f_{p+d}(G)$ but $f_p(G)>2n/7$.

\section{The triples forced by equality}\label{sec:triples}

The equality statement is immediate for the empty graph. Suppose now
that $G$ has $n>0$ vertices, no isolated vertices and a prescription
$p$ with $f_p(G)=2n/7$. Put $k=f_p(G)$. By integrality, $n=7a$ and
$k=2a$ for some positive integer $a$. The strict inequality proved
in Section~\ref{sec:comparison} when twins have different prescribed
parities shows that $p$ is constant on twin pairs.
Applying the lower bound to $p+d$ and Proposition~\ref{prop:coupled}
to $p$ gives
\begin{equation}\label{eq:other}
 k\le f_{p+d}(G)\le 8k-2n=k.
\end{equation}
For this prescription $p$, fix $L,M,I$ as in Section~\ref{sec:deletion}
and retain the notation of that section. By~\eqref{eq:other}, the
left-hand side of~\eqref{eq:both} is zero. Each of the three nonnegative
terms therefore vanishes. In particular, $t=n-3k=a$, and $|R|=2t$
forces $|R_i|=2$ for every $i\in I$. Thus
\begin{equation}\label{eq:sizes}
 |I|=a,\quad |R_i|=2\ (i\in I),\quad |U|=3k,\quad |S|=k,\quad |N|=2k.
\end{equation}
Let $\cF$ be the family defined in Section~\ref{sec:linear} for
$G[U]$, $p_U$ and $S$. Since $C=M[U,S]$ has rank $|S|=k$,
$\dim H=2k$. Every $x\in\cF$ satisfies $|x|\le k$, so Lemma~\ref{lem:change} gives
\begin{equation}\label{eq:maxh}
 |h|\le 2k\qquad(h\in H).
\end{equation}
Call $x\in\cF$ \emph{maximum} if $|x|=k$. If $h\in H$ has weight $2k$,
then every decomposition $h=x+y$ with $x,y\in\cF$ satisfies
$2k=|h|\le|x|+|y|\le2k$. Hence both summands are maximum and their
supports are disjoint.

\subsection{The coordinate blocks}

\begin{lemma}\label{lem:blocks}
There is a partition of $U$ into $k$ triples $B_1,\ldots,B_k$ such that
\[
 H=\{h\in\F^U:\one_{B_j}^Th=0\text{ for all }j\}.
\]
In particular $p_U$ is constant on each triple.
\end{lemma}

\begin{proof}
After permuting the coordinates, we may take the rows of
$[\Id_{2k}\mid D]$ as a basis of $H$, where $D$ is a $2k\times k$
matrix and $\Id_m$ is the identity matrix of order $m$.
The sum of the rows has weight $2k+|\one^TD|$, so
$\one^TD=0$ by~\eqref{eq:maxh}. Omitting any row from the sum leaves
$2k-1$ ones in the first $2k$ coordinates, so the corresponding row
of $D$ has weight at most one. For $1\le j\le k$, let $B_j$ consist
of position $2k+j$ and all $i\le2k$ with $D_{ij}=1$. These blocks
are disjoint and have odd size, since each column of $D$ has even
weight. The equations $h_{2k+j}=\sum_{i=1}^{2k}h_iD_{ij}$ defining
$H$ require even weight on each block. We call the coordinates outside
all the blocks \emph{free}, since they satisfy no further constraints.

The union of the singleton blocks is $W$, and $W\subseteq N$.
Call a block \emph{represented} if it meets $S$. Put
$\mathcal J=\{j:B_j\cap S=\varnothing\}$, $r=|\mathcal J|$ and
$B^*=\bigcup_{j\in\mathcal J}B_j$. Since
\[
 \im C=H^\perp=\spn\{\one_{B_1},\ldots,\one_{B_k}\},
\]
Lemma~\ref{lem:shift} gives vectors $v_j\in H$ supported on $S$ with
$M[U,U]v_j=\one_{B_j}$ for $j\in\mathcal J$. These vectors are
independent because their images are independent. Each $z\in\cF$
has even weight on every unrepresented block. Put
\[
 V_z=\spn\{v_j:j\in\mathcal J,\ z_{B_j}=0\}.
\]
Then $z+V_z\subseteq\cF$, since these translations leave $z_{B^*}$
unchanged. If $z$ is maximum, the projection of $V_z$ onto the
coordinates in $\supp z\cap S$ is injective. Otherwise adding a
nonzero vector in its kernel would increase $|z|$. On each unrepresented
block, $z$ has weight zero or at least two. Hence
\begin{equation}\label{eq:count}
 r-\tfrac12|z_{B^*}|\le\dim V_z\le|\supp z\cap S|
 \qquad(z\text{ maximum}).
\end{equation}

Omit one vertex from each block, choosing it in $S$ whenever possible.
The indicator vector $h$ of the remaining vertices is one at all free
coordinates. Thus $h\in H$ and $|h|=2k$. By Lemma~\ref{lem:change}, write
$h=x+y$ with $x,y\in\cF$. Both are maximum, and their disjoint supports
cover $|B^*|-r$ positions in $B^*$ and $k-(k-r)=r$ in $S$.
Adding~\eqref{eq:count} for $x,y$ yields
$2r-(|B^*|-r)/2\le r$, so $|B^*|\ge3r$. Each represented block
has odd size at least three, since $W\subseteq N$. Thus
$3k=|U|\ge |B^*|+3(k-r)\ge 3k$. There are no free coordinates and
$|B^*|=3r$. The summed inequalities are therefore tight, forcing equality
in both bounds of~\eqref{eq:count} for each of $x$ and $y$. In particular,
both projections are bijective.

Suppose that $B_j$ is a singleton, so $j\in\mathcal J$. Choose a vertex
of $\supp v_j$ and omit it from its block. Omit one vertex from each
other block. The indicator vector $h'$ of the remaining vertices again
lies in $H$ and has weight $2k$. Write $h'=x'+y'$ with $x',y'\in\cF$.
Their supports are disjoint and both vectors vanish on $B_j$.
By Lemma~\ref{lem:shift}, $x'+v_j$ and $y'+v_j$ also belong to $\cF$
and sum to $h'$, but both supports contain the chosen vertex, a contradiction.
All $k$ blocks therefore have size at least three and hence exactly
three. In particular $W=\varnothing$, and $p_U=C\one$ is constant
on each triple.
\end{proof}

\subsection{One distinguished vertex in each triple}

Retain $\mathcal J,r,B^*,v_j,V_z$ from the preceding proof. We say
that a vector \emph{misses} a set if it vanishes there. All members
of $\cF$ have the same weight parity on each triple, since their
differences lie in $H$.

\begin{lemma}\label{lem:neutral}
If $x\in\cF$ is maximum, then every member of $x+V_x$ is maximum.
\end{lemma}
\begin{proof}
For every $v\in V_x$, we have $V_{x+v}=V_x$ since $v$ vanishes on $B^*$.
It therefore suffices to prove $|x+v_j|=k$ for each generator $v_j$
of $V_x$ and then iterate. Fix $j\in\mathcal J$ with $x_{B_j}=0$.
List the zero coordinates of $x$, counting each coordinate in $B_j$
once and each coordinate outside $B_j$ twice. The resulting list has
$4k-3$ entries, since $x$ has $2k$ zeros. As $W=\varnothing$,
Lemma~\ref{lem:change} gives $D\le H$ with $x+D\subseteq\cF$ and at
least $\lceil(4k-3)/2\rceil=2k-1$ active coordinate forms in the list,
counting multiplicity. For $i=0,1$, let $a_i$ count the coordinates in
$\supp D$ where $x$ equals $i$. Then
\[
 2a_0-|\supp D\cap B_j|\ge2k-1,\qquad
 k+\tfrac12(a_0-a_1)\le k,
\]
where the second inequality follows by averaging over $x+D$
using~\eqref{eq:average}. Hence $k\le a_0\le a_1\le k$ and
$|\supp D\cap B_j|\le1$. Since every vector in $D$ has even weight
on $B_j$, all of them vanish there.

Every member of $x+D$ thus vanishes on $B_j$, so
$x+v_j+D\subseteq\cF$ by Lemma~\ref{lem:shift}. The $2k$ active
coordinates alone contribute $k$ to the mean weight on this translate.
No weight exceeds $k$, so every member, including $x+v_j$, is maximum.
\end{proof}

\begin{lemma}\label{lem:anchor}
Each triple contains exactly one vertex of $S$.
\end{lemma}
\begin{proof}
Take the maximum vectors $x,y$ with disjoint supports constructed in
the proof of Lemma~\ref{lem:blocks} by omitting a vertex of $S$ whenever
possible. If a triple $T$ lies in $S$, their supports together cover
two of its vertices, say $u,v$. Suppose that one support, say $\supp x$,
contains both.
By equality in~\eqref{eq:count}, the projection of $V_x$ onto the
coordinates in $\supp x\cap S$ is bijective. Let $w_u,w_v\in V_x$
be the preimages of the unit vectors at $u,v$, respectively.
Each $w\in\{w_u,w_v\}$ is supported on $S$ and satisfies
$|\supp w\cap\supp x|=1$. By Lemma~\ref{lem:neutral},
$|x|=|x+w|=|x|+|w|-2$, so $|w|=2$. Since $w\in H$, its other
nonzero coordinate is the third vertex of $T$. Thus $w_u+w_v=e_u+e_v$
belongs to $V_x$, yet adding it to $x$ decreases the weight by two,
contrary to Lemma~\ref{lem:neutral}. Hence $x,y$ each use one of $u,v$,
so every member of $\cF$ has odd weight on each triple contained in $S$.

From each triple meeting both $S$ and $N$, choose one vertex in $S$
and one in $N$. Let $h'\in H$ be the indicator of the chosen vertices.
By Lemma~\ref{lem:change} and~\eqref{eq:supported}, write $h'=x'+y'$
with $x',y'\in\cF$ whose supports outside $S$ partition the chosen
vertices of $N$. Both vectors miss $B^*$, so
\[
 V_{x'}=V_{y'}=\spn\{v_j:j\in\mathcal J\}
             =\{w\in H:\supp w\subseteq S\}.
\]
Indeed, the $r$ generators are independent, and the space on the right
has dimension $k-(k-r)=r$, since the $k-r$ triples meeting $S$ impose
independent parity equations on its $k$ coordinates. We can therefore
adjust $x'$ and $y'$ independently on $S$, preserving the parity of
each vector on each triple. Both remain in $\cF$ and miss $B^*$,
although their sum may change.

Maximize the weight of each vector on $S$. In a triple meeting both
$S$ and $N$, let $c$ be the number of vertices in $S$. Exactly one
vector uses the chosen vertex in $N$. Since the vectors have the same
weight parity on the triple, their weights on its $S$-part have
opposite parities and attain $c$ and $c-1$ in some order.
The triple contributes $c+(c-1)+1=2c$ to the combined weight.
On a triple contained in $S$, both vectors use all three vertices.
Thus their combined weight is $2|S|=2k$, so both are maximum.
If a triple $T$ contained at least two vertices of $S$, one of the
vectors would use all of $T\cap S$. Removing two of those vertices
is an allowed translation, since the adjusted vector still misses $B^*$.
This contradicts Lemma~\ref{lem:neutral}. Each triple therefore meets
$S$ in at most one vertex, and $|S|=k$ gives the assertion.
\end{proof}

\section{Recovering the extremal graphs}\label{sec:graph}

\subsection{Even sets meeting more than half of the pairs}

\begin{proof}[\normalfont\bfseries Proof of Theorem~\ref{thm:pairs}]
Let $P_1,\ldots,P_r$ be the given pairs in $F$. Suppose that every even
set in $F$ meets at most $r/2$ of them. For any $X\subseteq V(F)$
meeting all the pairs, put $D=A_F[X,X]$, $\eta=D\one$ and
$L_X=D+\Diag(\eta)$. Let
\[
 Z=\{u\in V(F)\setminus X:|N_F(u)\cap X|\text{ is even}\},
 \qquad B=A_F[X,Z].
\]
By~\eqref{eq:diag}, the affine space
$\mathcal A=\{x\in\F^X:L_Xx=\eta\}$ is nonempty. Since $L_X\one=0$,
the supports of $x$ and $\one+x$ partition $X$ into even sets for
each $x\in\mathcal A$. Together the two parts meet all $r$ pairs.
Thus each meets exactly $r/2$ pairs and no pair meets both. In particular,
$r$ is even and $x$ is constant on every pair contained in $X$.
Fix $Y\subseteq X$ containing exactly one vertex from each pair. The
map $x\mapsto x_Y$ is injective on $\mathcal A$, and its image is an
affine space of dimension $b=\dim\mathcal A$ in which every vector has
weight $r/2$. This space projects onto $\F^b$ on some $b$ coordinates,
so it contains a vector of weight at least $b$. Hence $b\le r/2$.

For any $\delta\in\F^Z$, use~\eqref{eq:diag} to solve
\[
 \begin{pmatrix}L_X&B\\ B^T&A_F[Z,Z]+\Diag(\delta)\end{pmatrix}
 \binom{x}{y}=\binom{\eta}{\delta}.
\]
Since $L_X\one=0$ and $B^T\one=0$, $(\one+x,y)$ is also a solution.
The supports of $(x,y)$ and $(\one+x,y)$ are even sets in $F$ and
together meet all $r$ pairs. Thus no pair meets both supports. Every
vertex of $\supp y$ would belong to both, so $y=0$. It follows that
$x\in\mathcal A$ and $B^Tx=\delta$. Since $X$ is nonempty, $x$ and
$\one+x$ are distinct elements of $\mathcal A$ with the same image
under $B^T$. Hence
\begin{equation}\label{eq:onto}
 B^T\mathcal A=\F^Z,\qquad 2^{|Z|}\le|\mathcal A|/2\le 2^{r/2-1}.
\end{equation}

We call the two vertices of each pair \emph{mates}.
We claim that for every vertex $u$, some pair other than its own
contains exactly one neighbor of $u$. Suppose the claim fails for $u$
and take $X=V(F)$. In the partition into two even sets obtained above,
the part containing $u$ also contains its mate. Every other pair
contributes an even number of neighbors of $u$ to this part.
Thus $u$ is not adjacent to its mate. Now take $X=V(F)\setminus\{u\}$.
Then $u\in Z$ and $N_F(u)$ is a union of full pairs. Hence
$(B^Tx)_u=0$ for all $x\in\mathcal A$, contrary to~\eqref{eq:onto}.

Finally, form $X$ by choosing one vertex from each pair independently
and uniformly. Conditional on $u\notin X$, switching the choice in
the pair given by the claim reverses the parity of $|N_F(u)\cap X|$.
Thus $\Pr(u\in Z)=1/4$. Summing over the $2r$ vertices gives
$\mathbb E|Z|=r/2$, whereas~\eqref{eq:onto} gives $|Z|\le r/2-1$
for every choice of $X$. This is a contradiction.
\end{proof}

\subsection{The graph on the pairs}

Return to the triples of Section~\ref{sec:triples}. For $1\le i\le k$,
let $s_i$ be the unique vertex of $B_i$ in $S$ and put
$P_i=B_i\setminus\{s_i\}$. The pairs $P_i$ partition $N$.
Let $K=M[S,S]$, with rows and columns indexed by $1,\ldots,k$
in the order $s_1,\ldots,s_k$. Each column of $C$ lies in $H^\perp$
and is constant on each triple. Thus $C$ repeats each row of $K$
three times. Since $C$ has rank $k$ and $C\one=p_U$, the matrix $K$
is nonsingular and $p_v=(K\one)_i$ for $v\in B_i$.

With $A=A_G$, define a graph $E$ on $U$ by setting, for distinct $u\in B_i$ and $v\in B_j$,
\begin{equation}\label{eq:E}
 (A_E)_{uv}=A_{uv}+K_{ij}.
\end{equation}
This includes the case $i=j$. Every $s_i$ is isolated in $E$.
For $X\subseteq U$, define $\rho=\rho(X)\in\F^k$ by
$\rho_i=|X\cap B_i|\pmod 2$ for $1\le i\le k$. Summing~\eqref{eq:E}
over $X\setminus\{v\}$ and taking degrees modulo two gives, for each
$v\in X\cap B_i$,
\begin{equation}\label{eq:test}
 d_{G[X]}(v)+p_v=d_{E[X]}(v)+(K(\one+\rho))_i+K_{ii}.
\end{equation}

Put $J=K^{-1}$ and $Z_0=\supp(J(\diag K))$. For any even set $Q$
in $E[N]$, there is a unique $T\subseteq S$ such that
$\one+\rho(Q\cup T)=\one_{Z_0}$, since each $s_i$ changes just one
coordinate. Now $K\one_{Z_0}=\diag K$, so the last two terms
in~\eqref{eq:test} cancel. Since all vertices of $T$ are isolated in
$E$, the set $Q\cup T$ is $p$-admissible in $G$. If $Z_0\ne\varnothing$, apply
Theorem~\ref{thm:pairs} to $E[\bigcup_{i\in Z_0}P_i]$ to obtain
such a $Q$ meeting $m>|Z_0|/2$ of these pairs. Its extension contains
two vertices from each triple whose pair is met, none from the other
triples indexed by $Z_0$, and just $s_i$ from each triple with
$i\notin Z_0$. Thus $|Q\cup T|=2m+k-|Z_0|>k$, a contradiction.

Hence $Z_0=\varnothing$ and $\diag K=0$. The extension of any even
set $Q$ in $E[N]$ now has size $k+2|\{i:P_i\subseteq Q\}|$, so
$Q$ contains no full pair. Thus the two vertices of each $P_i$ are
adjacent in $E$, since two nonadjacent vertices form an even set.
We also write $P_i$ for the edge they form. This edge is a bridge,
since a shortest cycle containing it would be induced and its vertices
would form an even set.

\begin{lemma}\label{lem:matching}
We have $p=\one$, and $G[U]$ consists of $a$ disjoint copies
of the complement of a path on six vertices.
\end{lemma}
\begin{proof}
The matrix $J$ is symmetric with zero diagonal, since
$y^TJy=(Jy)^TK(Jy)=0$ for all $y\in\F^k$. Let $\Gamma$ be the graph
on $\{1,\ldots,k\}$ with adjacency matrix $J$. For distinct $i,j$,
put $D=\supp(J(e_i+e_j))$. We claim that if $J_{ij}=1$ then
$D=\{i,j\}$, and if $J_{ij}=0$ then no edge of $E$ joins $P_i$ to $P_j$.
In the first case $i,j\in D$ and we take $e=P_i$. In the second
$i,j\notin D$ and we suppose there is an edge $e$ joining the two pairs.

Select the two ends of $e$ and mark both as roots in their component
of $E[N]$. In each other component mark one root, but do not select it.
Measure distance to the nearest root in each component. For each
$t\in D\setminus\{i,j\}$, select the endpoint of $P_t$ farther from
the roots. This is well defined since all roots in its component lie
on the same side of the bridge $P_t$. The selected endpoint has just
one neighbor closer to the roots, namely its mate. Every other neighbor
is one step farther away, since every path from it to a root passes
through the selected endpoint. Thus no two of these additional vertices
are adjacent, as each would have to be farther from the roots than the
other. Nor is any of them adjacent to an end of $e$.

Add all $s_t$ except $s_i,s_j$ to form $X$. The counts on $B_i,B_j$
are $2,0$ if $J_{ij}=1$ and $1,1$ otherwise. Each other triple
contributes two vertices if its index lies in $D$ and one otherwise.
Thus $\rho(X)+\one=\one_D$ and $K(\rho(X)+\one)=e_i+e_j$.
The only vertices of odd degree in $E[X]$ are the ends of $e$,
precisely the selected vertices of $B_i\cup B_j$. By~\eqref{eq:test},
$X$ is $p$-admissible. Thus $k+|D\setminus\{i,j\}|=|X|\le k$, so
$D\subseteq\{i,j\}$. In the first case this gives $D=\{i,j\}$.
In the second case it gives $D=\varnothing$, contrary to the
nonsingularity of $J$. This proves both claims.

The first claim shows that adjacent vertices of $\Gamma$ have the
same closed neighborhood, so each component is a clique. Its order
must be even, since otherwise its indicator vector would be a nonzero
element of $\ker J$. For even $m$, the adjacency matrix of $K_m$
satisfies $(\one\one^T+\Id_m)^2=\Id_m$ over $\F$. Thus $K=J$ and
$p_U=\one$.
For $z\in I$, we also have $p_z=1$ by~\eqref{eq:blocks}, since
$|R_z|=2$. Hence $p=\one$.

By the second claim and~\eqref{eq:E}, no edge of $G[U]$ joins triples
from different components of $\Gamma$. Fix a component of order $m$.
In $G$, the union of the corresponding triples contains no odd set
of size greater than $m$. Indeed, the $k-m$ distinguished vertices
from the other components induce disjoint cliques of even order.
Adding them to such a set would give an odd set of size greater than $k$.

Any two pairs in this component are joined by an edge of $E$. Otherwise
the two full pairs and the other $m-2$ distinguished vertices would
induce $K_{m+2}$ in $G$, giving an odd set of size $m+2$. For each
$i$ in the component, the remaining $m-1$ pairs induce a connected
subgraph of $E$. Only one endpoint of $P_i$ can have neighbors there, since
a path through that subgraph would otherwise bypass the bridge $P_i$.
Thus there is exactly one joining edge between any two pairs, and all
such edges at a given pair use the same endpoint.

Consequently, any $m-1$ pairs in this component induce in $G$
a $K_{2m-2}$ with the edges of a $K_{m-1}$ removed. The degrees
$2m-3$ and $m-1$ are odd. Thus $2m-2\le m$, forcing $m=2$.

For each edge $ij$ of $\Gamma$, write $P_i=\{a_i,b_i\}$ and
$P_j=\{a_j,b_j\}$ with joining edge $b_ib_j$ in $E$. By~\eqref{eq:E}
and the entries of $K$, the complement of $G[B_i\cup B_j]$ is the path
\[
 a_i,\ s_i,\ b_i,\ b_j,\ s_j,\ a_j.
\]
This gives the required $k/2=a$ components.
\end{proof}

\subsection{Restoring the deleted vertices}

\begin{proof}[\normalfont\bfseries Completion of the proof of Theorem~\ref{thm:main}]
By~\eqref{eq:other}, both $p$ and $p+d$ attain equality in the lower
bound. Applying Lemma~\ref{lem:matching} to each prescription, with
its own choice of the sets in Section~\ref{sec:deletion}, gives
$p=p+d=\one$. Thus all degrees in $G$ are even.
We now use $I,U$ and the sets $R_z$ from the construction for $p$.
Each component of $G[U]$ is the complement of a six-vertex path,
so it has minimum degree three, independence number two and clique
number three.

Fix $z\in I$ and recall that $R_z\subseteq U$ has size two.
On rows outside $R_z\cup\{z\}$ no diagonal term occurs in
$M(e_z+\one_{R_z})=e_z$, so~\eqref{eq:blocks} gives
\begin{equation}\label{eq:restore}
 A_{wz}=\sum_{v\in R_z}A_{wv}\qquad(w\in V(G)\setminus(R_z\cup\{z\})).
\end{equation}

We claim that $R_z$ lies in a single component of $G[U]$. Otherwise
some component $D$ contains exactly one vertex $v$ of $R_z$. The other
vertex has no neighbors in $D$, so~\eqref{eq:restore} gives
$A_{wz}=A_{wv}$ for all $w\in V(D)\setminus\{v\}$. Thus $z$ and $v$
are twins in $G[V(D)\cup\{z\}]$. If $zv$ is an edge, choose three
neighbors of $v$ in $D$. Two of them must be adjacent. Together with
$z$ and $v$ they induce a $K_4$.

If $zv$ is a nonedge, take the first three vertices $v,x,y$ of a
shortest path in $D$ from $v$ to a nonneighbor. Such a path exists
since $D$ is connected and $v$ is not universal. Since the path is
shortest, $v$ and $y$ are nonadjacent. Thus $z$ is adjacent to $x$ but not to $y$,
so $z,v,x,y$ induce a claw centered at $x$.

In both cases we have an odd set of size four containing $z$.
For each other component $D'$ of $G[U]$, we adapt the two-vertex
argument of Guo et al.~\cite[proof of Proposition~28]{Guo}.
In $D'$ choose two adjacent nonneighbors of $z$ or two nonadjacent
neighbors of $z$. If neither choice were possible, the nonneighbors
would form an independent set of size at most two and the neighbors
a clique of size at most three, whereas $D'$ has six vertices.
Add all these pairs. Since distinct components
of $G[U]$ have no edges between them, each new vertex has degree one.
Of the original four, only $z$ can gain neighbors, and it gains zero
or two per pair. This gives an odd set of size $4+2(a-1)>2a=\fo(G)$,
a contradiction.

For $z\in I$, let $D_z$ be the component of $G[U]$ containing $R_z$.
By~\eqref{eq:restore}, all neighbors of $z$ in $U$ lie in $D_z$.
Every component of $G[U]$ has a neighbor in $I$, since it contains
vertices of degree three whereas all degrees in $G$ are even.
Thus $z\mapsto D_z$ maps $I$ onto the set of components of $G[U]$.
Both sets have size $a$, so the map is bijective.

Fix $z\in I$. It is the only vertex in $I$ with a neighbor in $D_z$.
The four internal vertices of the path $\overline{D_z}$ have degree
three in $D_z$, and its endpoints have degree four in $D_z$.
By parity, the neighbors of $z$ in $U$ are precisely those four
internal vertices. For $z'\in I\setminus\{z\}$,
taking $w=z'$ in~\eqref{eq:restore} gives $A_{z'z}=0$, since $z'$ has
no neighbor in $R_z\subseteq V(D_z)$. Thus $I$ is independent.
In the complement of $G[V(D_z)\cup\{z\}]$, the vertex $z$ joins the
two ends of the path to form a seven-cycle. Hence $G$ consists of
$a$ disjoint copies of $\overline{C_7}$.
\end{proof}

\section{Concluding remarks}

Throughout this section, $G$ is a nonempty $n$-vertex graph without
isolated vertices. Let $\chi(G)$ denote its chromatic number.
Scott~\cite{Scott} proved that $\fo(G)\ge n/(2\chi(G))$ and asked whether
the factor $2$ could be removed. Wang and Wu~\cite{WW} gave bipartite
counterexamples and proved the stronger bound for line graphs.
Ning~\cite{Ning} extended the latter result to claw-free graphs.
If $\chi(G)\ge 4$, Theorem~\ref{thm:main} gives
$f_p(G)\ge 2n/7>n/\chi(G)$ for every prescription $p$.

Following Guo et al.~\cite[Problem~2]{Guo}, for each integer $j\ge2$
let $t_j$ be the least real number $t\ge1$ such that $\fo(G)\ge n/(tj)$
for every $n$-vertex graph without isolated vertices and with chromatic
number $j$. Theorem~\ref{thm:main} gives $t_4=1$ and $t_3\le7/6$.

Corollary~\ref{cor:exact} determines both minima for each $n\ge 2$.
For connected graphs, put
\[
 c_\sigma^{\,*}=\liminf_{n\to\infty}
 \min_{\substack{|V(G)|=n\\G\ \mathrm{connected}}}\frac{f_\sigma(G)}{n}
 \qquad (\sigma\in\{\mathrm{o},\mathrm{oe}\}).
\]
Theorem~\ref{thm:main} and the examples below give
\[
 \frac{2}{7}\le c_{\mathrm{o}}^{\,*}\le \frac{2}{5}
 \qquad\text{and}\qquad
 \frac{2}{7}\le c_{\mathrm{oe}}^{\,*}\le\frac{1}{3}.
\]

For each integer $m\ge 1$, form $G_m$ from $m$ disjoint copies of $C_5$
by adding a vertex $z$ adjacent to exactly four vertices of each cycle.
An odd set avoiding $z$ meets each cycle in at most two vertices,
since any four vertices of $C_5$ induce a path. If $z$ is selected,
every selected neighbor of $z$ must have even degree among the
selected vertices of its cycle. The unique nonneighbor of $z$ on
that cycle, if selected, would be the only vertex of odd degree
there, contrary to the handshaking lemma. Thus the selected vertices
on the cycle form an even set in a four-vertex path and hence an
independent set of size at most two. It follows that $\fo(G_m)\le 2m+1$,
so $\fo(G_m)\le 2m$ by parity. Taking an edge from each cycle gives equality.

\begin{samepage}
For the second example, form $G'_m$ from $m$ disjoint triangles by
adding a vertex $z$ adjacent to exactly two vertices of each triangle.
Prescribe odd degree at $z$ and at one neighbor of $z$ in each triangle,
and even degree elsewhere. Selecting $z$ reverses the required internal
parities at its two neighbors in each triangle. In either case exactly
one vertex per triangle is prescribed odd degree within the triangle.
As in the proof of Corollary~\ref{cor:exact}, at most one vertex per
triangle can be selected. Hence $\foe(G'_m)\le m+1$.

Since $|V(G_m)|=5m+1$ and $|V(G'_m)|=3m+1$, letting $m\to\infty$
gives the stated upper bounds. What are the values of $c_{\mathrm{o}}^{\,*}$
and $c_{\mathrm{oe}}^{\,*}$? In particular, do they coincide?
\end{samepage}

\section*{Declaration on the Use of Generative AI}

The author used AI to explore mathematical ideas and to develop and refine proofs.
It was also used to check mathematical arguments, review the literature and prepare the manuscript.
The author takes full responsibility for the content of this paper.

\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{4pt plus 1pt minus 1pt}

\end{document}